\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Overlap order and slow heat-bath dynamics in the Edwards-Anderson spin glass},
pdfauthor={Yan Ru Pei},
pdfkeywords={Edwards-Anderson model, spin glass, overlap order, heat-bath dynamics, equilibrium autocorrelation, blue percolation}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\calC}{\mathcal C}
\newcommand{\calT}{\mathcal T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\title{\bfseries Overlap order and slow heat-bath dynamics\\ in the Edwards-Anderson spin glass}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768529}{\nolinkurl{https://doi.org/10.5281/zenodo.25768529}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\begin{abstract}
Consider the zero-field Edwards-Anderson model with independent fair unit signs on the cubic lattice at positive finite temperature. Suppose the spatial overlap has positive second moment in a subsequential periodic limit. We study the equilibrium heat-bath autocorrelation of a nearest-neighbor spin product, centered in the selected Gibbs measure and averaged over the disorder and the measure. In three dimensions we prove that its time integral up to \(T\) grows faster than \(\log T\). If this autocorrelation tends to zero, the same holds for a single spin after subtraction of its plateau, and the product of the two integrals grows at least linearly. In dimensions four and five the two integrals cannot both remain bounded. The proof converts a lower bound on the response across each separating cut into a bound on time averages of local autocorrelations at scales quadratic in the distance. The existence of overlap order remains open.
\end{abstract}

\section{Overlap and equilibrium relaxation}

How slowly must a local observable relax if two independent equilibrium spin configurations retain a nonzero spatial overlap? A single spin can remember the choice of orientation in a pair of spin-flip-related states forever. The product of two neighboring spins is even under that flip. We show that in three dimensions even this product must have a divergent integrated autocorrelation if there is overlap order. When the bond autocorrelation tends to zero, the result also constrains the relaxation of a spin \emph{after} its persistent part is removed.

\subsection*{The selected limit}
Fix an integer \(d\ge 2\) and \(0<\beta<\infty\). On periodic cubic boxes with side tending to infinity, let the nearest-neighbor couplings \(J_e\) be independent fair signs. At zero field the Gibbs weight of a spin configuration \(\sigma\) is
\[
 \exp\left(\beta\sum_e J_e X_e(\sigma)\right),
 \qquad X_{\{u,v\}}(\sigma)=\sigma_u\sigma_v,\qquad \sigma_u\in\{-1,1\}.
\]
Given \(J\), draw two independent Gibbs samples \(\sigma,\tau\) and put \(q_x=\sigma_x\tau_x\). In the Chayes--Machta--Redner representation~\cite{CMR}, with the spin-glass rule of Machta, Newman and Stein~\cite[Equation~(10)]{MNS}, independently activate each edge satisfying \(J_e X_e(\sigma)=J_e X_e(\tau)=1\) with probability \(1-e^{-4\beta}\). These are the blue bonds. Leave every other edge vacant. Blue components have constant overlap sign.

Let \(\nu\) be any subsequential local limit of the joint law of couplings, replicas and blue bonds. Write \(\Lambda_n=[-n,n]^d\cap\Z^d\), and let \(x\leftrightarrow\infty\) denote membership in an infinite blue component. Define
\[
 Q=\lim_{n\to\infty}\frac{1}{|\Lambda_n|}\sum_{x\in\Lambda_n}q_x,
 \qquad
 D_s=\lim_{n\to\infty}\frac{1}{|\Lambda_n|}\sum_{x\in\Lambda_n}
    \ind_{\{q_x=s,\ x\leftrightarrow\infty\}},
 \qquad s=\pm1.
\]
These limits exist almost surely and in \(L^2(\nu)\) by stationarity and the spatial ergodic theorem. Each density counts sites in \emph{all} infinite components of its sign.

Physics Commons problem
\href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-015442}{PC-015442}~\cite{PC}
asks whether \(\E_\nu[(D_+-D_-)^2]>0\) can occur for some finite \(d,\beta\) and some such limit. The condition is equivalent to
\[
 q:=\E_\nu[Q^2]>0
\]
by Pei~\cite[Theorem~1]{Density}. The imbalance hypothesis also implies the existence of distinct spin-flip-related Gibbs states~\cite[Proposition~6.1]{Blue}. Section~\ref{sec:pair} includes the implication from imbalance to overlap order proved in~\cite[Corollary~6.4]{Blue}.

\subsection*{Two autocorrelations}
Along a further subsequence retain the random Gibbs measure itself in the limit. Write \(\Gamma\) for this measure and \(\E\) for expectation over \((J,\Gamma)\). Given the pair, the replicas are independent with common law \(\Gamma\). Section~\ref{sec:pair} justifies this construction.

At the same \(J,\beta\), run the continuous-time spin heat bath in equilibrium. Each site has a rate-one clock and at each ring its spin is resampled from its conditional Gibbs law. The couplings stay fixed. Let \(P_t\) be the resulting semigroup on spin observables. For \(e_0=\{0,\mathbf e_1\}\), with \(\mathbf e_1\) the first coordinate vector, define
\begin{align}
 B(t)&=\E\big[\Gamma(X_{e_0}P_t X_{e_0})-\Gamma(X_{e_0})^2\big],\label{eq:B}\\
 S(t)&=\E\Gamma(\sigma_0 P_t\sigma_0)-
           \lim_{v\to\infty}\E\Gamma(\sigma_0 P_v\sigma_0).\label{eq:S}
\end{align}
Both functions are nonnegative, nonincreasing and determined by \(\nu\). The subtraction in~\eqref{eq:B} is the limit of the finite-torus centering. It may leave a plateau \(B(\infty)=\lim_{t\to\infty}B(t)\). In~\eqref{eq:S} we subtract the entire long-time limit, taken in infinite volume. Section~\ref{sec:tail} identifies both subtractions.

Put \(a=(d-1)/2\) and fix an integer \(p>a\). For \(C=B,S\), or for any nonnegative bounded autocorrelation \(C\), write
\[
 L_C(T)=T^{-p}\int_0^T t^{p-1} C(t)\dd t,\qquad
 I_C(h,T)=\int_0^T t^{h-1}C(t)\dd t,\qquad h>0.
\]

\begin{theorem}\label{thm:main}
Suppose \(q>0\) in the selected periodic limit. For all sufficiently large \(T\),
\begin{align}
 L_B(T)&\ge cT^{-a},\label{eq:Bbound}\\
 L_S(T)L_B(T)&\ge cT^{-a}\qquad\text{if }B(\infty)=0.\label{eq:product}
\end{align}
In fact
\begin{equation}\label{eq:diverge}
 T^a L_B(T)\longrightarrow\infty,\qquad
 \frac{I_B(a,T)}{\log T}\longrightarrow\infty.
\end{equation}
If \(B(\infty)=0\), both limits in~\eqref{eq:diverge} also hold for \(S\), and for all sufficiently large \(T\),
\begin{equation}\label{eq:ordinary}
 I_S(1,T)I_B(1,T)\ \ge\
 \begin{cases}
 cT^{(5-d)/2},&2\le d<5,\\
 c'(\log T)^2,&d=5.
 \end{cases}
\end{equation}
The positive constants \(c,c'\) and the starting times for these inequalities can be chosen in terms of \(d,\beta,p,q\) alone.
\end{theorem}

In dimension three \(a=1\). The bond integral grows faster than \(\log T\), even if its plateau vanishes. In that case the two integrals each grow faster than \(\log T\) and their product is at least linear. In dimensions four and five, finiteness of both integrals rules out order. Indeed a finite bond integral already forces \(B(\infty)=0\).

\subsection*{What links the spatial and temporal estimates}
Feng-Yuan Kuang's contribution~\cite{Kuang} to PC-015442 reports a high-temperature exclusion of imbalance. For independent fair unit signs at zero field the bound on each disorder-averaged spin-glass susceptibility row is \(1+500((\cosh 2\beta)^\Delta-1)\) when \((\Delta-1)\beta^2\le 0.58\), with \(\Delta=2d\) on the tori. Theorem~\ref{thm:main} gives a necessary condition for order at any fixed positive finite temperature and leaves the range of possible temperatures undecided.

There are precedents for slow local relaxation in disordered systems. De Santis~\cite[Theorem~2]{DS} proves long spin memory at low temperature in special disorder blocks of the two-dimensional Edwards--Anderson model. Wouts~\cite[Theorem~2.2]{Wouts} gives power lower bounds for disorder moments of the plus-phase spin autocorrelation in a dilute ferromagnet under temperature and dilution hypotheses. Here we ask how overlap order constrains the disorder-averaged relaxation of a fixed spin and a fixed bond product.

The spatial input is the first-moment cut estimate of Pei~\cite[Section~2, Lemma~3, Equation~(5)]{Link}. That paper applies the estimate to equal-time bond fluctuations on free squares and studies perturbations of the couplings. Here we use it for spin dynamics at fixed couplings. A pair of distant spins whose mean absolute correlation stays positive forces a lower bound on the expected Euclidean norm of its covariances with the bond products across \emph{each} separating shell. A shell of radius \(r\) has order \(r^{d-1}\) edges. Adapting the polynomial argument of~\cite{GH,MSWgeneral,MSWising,Goel,Xu} to the continuous-time heat bath, we control each of these covariances by two time averages at \(T=r^2\). Summing and squaring yields the power \(T^{-(d-1)/2}\).

The spin pair initially supplies only a bounded factor in this argument. If \(B(\infty)=0\), almost every pure component of \(\Gamma\) agrees with \(\Gamma\) on the mean of every bond product. We can then send one spin of the pair to infinity with the shell fixed. The resulting estimate involves a single spin within a pure component, and the bounded factor becomes the time average \(L_S\) in~\eqref{eq:product}.

\section{From a density imbalance to a distant spin pair}\label{sec:pair}

Periodically extend the signs and the spin configurations from the torus to the lattice. The space of sign configurations and the space of spin configurations are compact and metrizable in the product topology. So is the space of probability measures on spin configurations in the weak topology. Along the subsequence defining \(\nu\), pass to a further weak limit of the joint law of the couplings and the periodically extended Gibbs measure. This gives \((J,\Gamma)\).

The map \(\Gamma\mapsto\Gamma(f)\) is continuous for every cylinder function \(f\). Products \(\Gamma(f)\Gamma(g)\) thus recover the limiting two-replica law when tested against cylinder functions of \(J\). Averaging the local blue activations gives continuous functions of the local spins and signs as well. Consequently sampling from \(\Gamma\) twice independently and then using the stated activation rule recovers \(\nu\). Conditioning on the signs alone need not give this independence.

Almost surely \(\Gamma\) is spin-flip symmetric and satisfies the lattice Gibbs specification at \(J,\beta\). For the latter assertion, fix a finite set and a cylinder test. Once the set, its neighbors and the test fit inside a single copy of the torus, the Gibbs resampling identity holds for the extended measure. Its two sides are continuous functions of the signs and measure since the kernel is local. The identity therefore holds almost surely in the limit, simultaneously for a countable determining family of tests and all finite sets. The law of \((J,\Gamma)\) also inherits translations, coordinate permutations and reflections.

\begin{lemma}\label{lem:pair}
If \(q>0\), there are sites \(y\) of arbitrarily large sup norm such that
\begin{equation}\label{eq:pair}
 \E|\Gamma(\sigma_0\sigma_y)|\ge q/2.
\end{equation}
In particular this holds if \(\E_\nu[(D_+-D_-)^2]>0\).
\end{lemma}

\begin{proof}
Independence given the selected measure gives
\begin{equation}\label{eq:replica}
 \E_\nu[q_xq_y]=\E\big[\Gamma(\sigma_x\sigma_y)^2\big].
\end{equation}
The left side averaged over \(x,y\in\Lambda_n\) tends to \(q\) by \(L^2\) convergence of the spatial overlap. If~\eqref{eq:pair} failed for all sufficiently distant \(y\), stationarity and \(u^2\le |u|\) on \([-1,1]\) would give a limit superior at most \(q/2\). Pairs at any bounded separation have vanishing proportion.

For the last assertion we give the fair-sign version of the odd-monomial expansion and local reweighting of Pei~\cite[Propositions~6.2 and 6.3, Corollary~6.4 and Appendix~F]{Blue}. Put
\[
 u_x=q_x\ind_{\{x\leftrightarrow\infty\}},\qquad
 u_x^{(n)}=q_x\ind_{\{x\leftrightarrow\partial(x+\Lambda_n)
                      \ \mathrm{in}\ x+\Lambda_n\}},
\]
where the boundary consists of sites at sup distance \(n\) from \(x\). These local variables converge to \(u_x\) in \(L^2(\nu)\). By stationarity and the triangle inequality, the error in any cube average in \(L^2\) is at most \(\|u_0^{(n)}-u_0\|_2\). The spatial mean of \(u\) is \(D_+-D_-\).

Average \(u_x^{(n)}\) over the activation coins with the signs and spins fixed. The result changes sign under a global flip of either replica since eligibility of blue edges is unchanged. Thus its expansion in spin monomials contains only products
\[
 \sigma_{x+A}\tau_{x+B},\qquad
 A,B\subseteq\Lambda_n,\quad |A|,|B|\ \text{odd},
 \qquad \sigma_U:=\prod_{z\in U}\sigma_z .
\]
The coefficients depend on the local signs and have absolute value at most one by the uniform-spin formula for the coefficients. For disjoint balls the two local coin averages factorize conditional on the signs and replicas.

We compare each odd pair of monomials with the two spins at their centers. For odd \(A,C\subseteq\Lambda_n\), join up the sites of \(A\triangle\{0\}\) in pairs along paths in \(\Lambda_n\), and do the same for \(C\triangle\{0\}\). Reduce edge multiplicities modulo two, translate the first set of edges to \(x\) and the second to \(y\), and take their symmetric difference \(H\). The odd-degree vertices give
\[
 O\prod_{e\in H}X_e=\sigma_{x+A}\sigma_{y+C},
 \qquad O=\sigma_x\sigma_y .
\]
On a sufficiently large finite torus write \(\Gamma_J\) for the torus Gibbs measure. For \(F\subseteq H\) let \(J^F\) reverse the signs on \(F\), and set
\[
 b=\tanh(2\beta),\qquad W_F=\prod_{e\in F}(1-bJ_e X_e).
\]
Changing these signs multiplies the Gibbs weight by \(\cosh(2\beta)^{|F|}W_F\), so
\begin{equation}\label{eq:flip}
 \Gamma_J(W_F)\Gamma_{J^F}(O)=\Gamma_J(O W_F).
\end{equation}
Sum~\eqref{eq:flip} with coefficients \((-1)^{|H|-|F|}\). On the right only the full product survives, giving
\[
 \left(\prod_{e\in H}(-bJ_e)\right)\Gamma_J(\sigma_{x+A}\sigma_{y+C}).
\]
Take \(L^2\) norms over the signs. The disorder law is invariant under each reversal, \(\Gamma_J(W_F)\le(1+b)^{|F|}\), and \(b>0\). The triangle inequality gives
\[
 \|\Gamma_J(\sigma_{x+A}\sigma_{y+C})\|_2
 \le b^{-|H|}\sum_{F\subseteq H}(1+b)^{|F|}\|\Gamma_J(O)\|_2
 =\left(\frac{2+b}{b}\right)^{|H|}\|\Gamma_J(O)\|_2 .
\]
Pass to the selected limit at fixed \(x,y,n\). The size of \(H\) is bounded in terms of \(n,d\) alone. For each term from the two local expansions, apply Cauchy--Schwarz to the two replicas' monomial means, using the absolute bound on the coefficients. Summing the finitely many terms gives, for disjoint balls,
\[
 |\E_\nu[u_x^{(n)}u_y^{(n)}]|
 \le C(n,d,\beta)\,\E\big[\Gamma(\sigma_x\sigma_y)^2\big].
\]
If \(q=0\), average this estimate over pairs in a growing cube and use~\eqref{eq:replica}. At fixed \(n\), the excluded pairs have vanishing proportion. Hence the cube averages of \(u^{(n)}\) tend to zero in \(L^2\). The uniform one-site error bound then gives \(\E_\nu[(D_+-D_-)^2]=0\) on letting \(n\to\infty\).
\end{proof}

\section{A lower bound on every separating shell}\label{sec:shell}

For an integer \(r\ge1\) let \(\calC_r\) be the set of edges with exactly one endpoint in \(\Lambda_r\). Its size satisfies
\begin{equation}\label{eq:size}
 |\calC_r|=2d(2r+1)^{d-1}\le M r^{2a},\qquad M=2d\,3^{d-1}.
\end{equation}
For a spin law \(\mu\) use \(\Cov_\mu(f,g)=\mu(fg)-\mu(f)\mu(g)\). We need the expected norm of the vector of covariances on this shell. Taking the norm before averaging will allow us to separate the two autocorrelations in Section~\ref{sec:rates}.

\begin{lemma}[Separating cut, Pei~{\cite[Section~2]{Link}}]\label{lem:cut}
For \(\|y\|_\infty\ge 2r+1\) put \(Y=\sigma_0\sigma_y\). Then
\begin{equation}\label{eq:cut}
 \E|\Gamma(Y)|
 \le A\,\E\sqrt{\sum_{e\in\calC_r}\Cov_\Gamma(Y,X_e)^2},
 \qquad A=\frac{\pi(e^{4\beta}-1)}{8}.
\end{equation}
\end{lemma}

\begin{proof}
We reproduce the sign case to fix the normalization and the passage to the limit. On a large torus condition on all signs off \(\calC_r\), and denote expectation over the cut signs by \(\E_r\). The function \(f(J)=\Gamma_J(Y)\) is odd under simultaneous reversal of these signs, since flipping the spins inside the cut restores the weight and reverses \(Y\). Thus \(\E_r f=0\).

For a function \(h\) on the cut signs put
\[
 D_e h(J)=\frac{h(J)-h(J^{\{e\}})}{2},\qquad
 T_z h(J)=\E_\xi h(J\xi),
\]
where the \(\xi_e\) on the cut are independent signs of mean \(z\), and exterior signs stay fixed. Take \(h=\operatorname{sgn}f\), with value zero at zero. Expanding in products of signs gives
\[
 \E_r|f|=\int_0^1 \E_r\sum_{e\in\calC_r} D_e f\,D_e T_z h\,\frac{\dd z}{z}.
\]
Indeed the constant coefficient of \(f\) vanishes and each monomial of degree \(k\ge1\) receives weight \(\int_0^1 k z^{k-1}\dd z=1\). For \(0<z<1\), averaging first in \(\xi_e\) gives
\[
 D_e T_z h(J)=\frac{z}{1-z^2}\E_\xi[(\xi_e-z)h(J\xi)] .
\]
The standardized centered coordinates of \(\xi\) are orthonormal. By Bessel's inequality and \(|h|\le1\), the Euclidean norm of \(D T_z h(J)\) is bounded pointwise by \(z/\sqrt{1-z^2}\). Integrating yields the sign-cube \(L^1\) Poincar\'e bound \(\E_r|f|\le(\pi/2)\E_r\|Df\|_2\) of Ben-Efraim and Lust-Piquard~\cite[Theorem~1.1]{BELP}. See also~\cite{ILHV} for the constant and related proofs.

By~\eqref{eq:flip} with \(F=\{e\}\),
\[
 |D_e f|
 =\frac{b|\Cov_{\Gamma_J}(Y,X_e)|}{2(1-bJ_e\Gamma_J(X_e))}
 \le\frac{e^{4\beta}-1}{4}|\Cov_{\Gamma_J}(Y,X_e)|,
\]
since \(b/[2(1-b)]=(e^{4\beta}-1)/4\). Average over the exterior signs and pass to the local limit for the fixed shell and \(y\).
\end{proof}

Choose a sequence of \(y\)'s from Lemma~\ref{lem:pair} tending to infinity. For each fixed \(r\), all sufficiently distant members give
\begin{equation}\label{eq:lower}
 \E\sqrt{\sum_{e\in\calC_r}\Cov_\Gamma(Y,X_e)^2}
 \ge h_0,\qquad h_0=\frac{q}{2A}.
\end{equation}

\section{Heat-bath dynamics and the spin tail}\label{sec:tail}

We next identify the persistent part of a local autocorrelation. This will allow us to replace \(Y\) in~\eqref{eq:lower} by \(\sigma_0\) within pure states when \(B(\infty)=0\).

\subsection*{Dynamics at fixed couplings}
Fix \(J\) and any Gibbs measure \(\mu\) for these signs. Let \(K_i\) be the one-site heat-bath conditional expectation given all spins off \(i\). In \(L^2(\mu)\), \(K_i\) and \(Q_i=I-K_i\) are complementary orthogonal projections. With sites outside a finite set \(V\) frozen, the semigroup is
\[
 P_t^V=\exp(-tH_V),\qquad H_V=\sum_{i\in V}Q_i.
\]
Couple the processes on different sets by the same independent unit-rate Poisson clocks and uniform random variables for the resampling decisions. A change at graph distance at least \(n\) from \(m\) observed sites can affect their values at time \(t\) only along a backward nearest-neighbor path with at least \(n\) successive rings in time order. For a prescribed path the expected number of ordered \(n\)-tuples of rings is \(t^n/n!\), including paths revisiting sites by the Poisson factorial moment formula. Summing over the first \(n\) steps gives a probability bound
\begin{equation}\label{eq:path}
 m(2dt)^n/n!.
\end{equation}
This bound applies both to changes of the initial spins and to suppressing distant updates. At each fixed time it yields a uniform approximation to \(P_t f\) for every bounded local \(f\) using finitely many spins and couplings. The same approximation applies on a torus containing that neighborhood.

Consequently \(P_t^V\to P_t\) strongly on \(L^2(\mu)\) as \(V\) increases to the lattice, first on local functions and then by density and contraction. The limit is a self-adjoint semigroup preserving \(\mu\). Strong continuity follows first on local functions by considering rings on their support near time zero, then on all of \(L^2(\mu)\). Write \(P_t=\exp(-tH)\) for its nonnegative self-adjoint generator in this sign convention. For a local function \(f\), its connected autocorrelation
\[
 C_f^\mu(t)=\mu(f P_t f)-\mu(f)^2
\]
is the Laplace transform of the positive spectral measure for \(f-\mu(f)\). In particular it is nonnegative and nonincreasing.

\subsection*{The fixed subspace}
Let \(\calT\) be the spin tail, the intersection of the \(\sigma\)-fields of spins outside increasing cubes. Every tail function is fixed by the dynamics on each finite \(V\), hence by \(P_t\). Conversely let \(f\in L^2(\mu)\) be fixed by \(P_t\) for all \(t\). For every finite \(V\),
\begin{equation}\label{eq:inverse}
 \|f\|_2^2=\langle f,(I+H)^{-1}f\rangle
 \le\langle f,(I+H_V)^{-1}f\rangle\le\|f\|_2^2 .
\end{equation}
For \(W\supseteq V\), \(H_W\ge H_V\), so \((I+H_W)^{-1}\le(I+H_V)^{-1}\) by inverse order for positive invertible operators. The middle inequality follows on passing to the strong limit in \(\int_0^\infty e^{-t}P_t^W\dd t\). Equality in~\eqref{eq:inverse} implies \(H_V f=0\), whence \(Q_i f=0\) at all sites in \(V\). Given the exterior of \(V\), the conditional Gibbs law assigns positive mass to every configuration in \(V\). Invariance under each one-site projection thus makes \(f\) constant on this finite configuration space almost surely. Taking increasing \(V\) and using reverse martingale convergence gives \(f\in L^2(\calT,\mu)\). It follows by the spectral theorem that \(P_t\) converges strongly to conditional expectation on \(\calT\) as \(t\to\infty\).

\subsection*{Tail components and centering}
Disintegrate \(\Gamma\) by the spin tail. Write \(\alpha\) for the resulting conditional measures, \(\rho_\Gamma\) for their distribution, and \(\E_*\) for expectation over \((J,\Gamma,\alpha)\). Here are details ensuring this construction also applies to the random \(\Gamma\). For each of the countably many cylinder events, take the limit of its Gibbs predictions from the exterior of expanding cubes. These are conditional expectations under \(\Gamma\) for every fixed \(J,\Gamma\) satisfying the specification. Reverse martingale convergence supplies the limits almost surely. They are jointly measurable and consistent on the finite spin spaces, hence define a probability kernel. The Gibbs identities pass to these conditional measures by testing against tail events. For each cylinder event the limiting prediction is tail measurable and therefore is constant \(\alpha\)-almost surely with value equal to the probability of the event under \(\alpha\), for almost every component. Applying reverse martingale convergence to the same Gibbs predictions within \(\alpha\) shows that the tail conditional expectation of each cylinder indicator equals its mean. Cylinder density gives tail triviality. Thus the components are pure Gibbs measures.

The semigroup acts by the same local rule at fixed \(J\) in each component. The tail projection and disintegration give
\begin{align}
 S(t)&=\E_* C_{\sigma_0}^\alpha(t),\label{eq:spinpure}\\
 B(t)&=B(\infty)+\E_* C_{X_{e_0}}^\alpha(t),\qquad
 B(\infty)=\E_*\big[(\alpha(X_{e_0})-\Gamma(X_{e_0}))^2\big].\label{eq:bondpure}
\end{align}
Indeed \(\lim_{t\to\infty}\Gamma(fP_t f)=\int\alpha(f)^2\,\rho_\Gamma(\mathrm d\alpha)\). Subtracting this limit gives the component autocorrelations, while subtracting \(\Gamma(f)^2\) leaves the additional variance in~\eqref{eq:bondpure}. In particular a single spin-flip pair has identical bond means in its two orientations. Its centered spin autocorrelation within either pure state equals that in the mixture after removal of the spin plateau.

The path bound~\eqref{eq:path} shows that for each fixed \(t\), \(\E\Gamma(X_{e_0}P_t X_{e_0})\) is the limit of the one-replica torus expression. The subtraction in~\eqref{eq:B} is
\[
 \E[\Gamma(X_{e_0})^2]=\E_\nu[X_{e_0}(\sigma)X_{e_0}(\tau)].
\]
Thus both terms are determined by \(\nu\). Centering by the mean conditional on \(J\) alone would add \(\E[\Var(\Gamma(X_{e_0})\mid J)]\) at every time. The same one-replica limit for the spin determines the first term of~\eqref{eq:S}, hence also its subsequent infinite-time limit. The order of limits throughout is volume first at fixed time, then time tending to infinity.

\begin{lemma}\label{lem:pure}
Suppose \(q>0\) and \(B(\infty)=0\). For every \(r\ge1\),
\begin{equation}\label{eq:purecut}
 \E_*\sqrt{\sum_{e\in\calC_r}\Cov_\alpha(\sigma_0,X_e)^2}
 \ge h_0 .
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:bondpure}, symmetry and countability, \(\alpha(X_e)=\Gamma(X_e)\) simultaneously for every edge almost surely. For \(r\) fixed and \(e\in\calC_r\), as \(y\) escapes to infinity,
\begin{equation}\label{eq:remove}
 \Cov_\Gamma(\sigma_0\sigma_y,X_e)=
 \int\alpha(\sigma_y)\Cov_\alpha(\sigma_0,X_e)\,\rho_\Gamma(\mathrm d\alpha)
 +o_{L^1}(1).
\end{equation}
Indeed, put \(g=\sigma_0(X_e-\alpha(X_e))\) in each component. The difference in~\eqref{eq:remove} is the integral of \(\Cov_\alpha(g,\sigma_y)\). For any \(n<\|y\|_\infty\) this covariance has absolute value at most
\[
 \alpha\left(\left|\alpha(g\mid\mathcal F_{\Lambda_n^c})-\alpha(g)\right|\right).
\]
Here \(\mathcal F_{\Lambda_n^c}\) is the \(\sigma\)-field of exterior spins. This bound tends to zero as \(n\to\infty\) by tail triviality and reverse martingale convergence. Bounded convergence over components proves the \(L^1\) claim.

Take \(y\) along the sequence in~\eqref{eq:lower} with \(r\) still fixed. There are only finitely many edges in the shell, so the expected Euclidean norm of the errors tends to zero. Apply the triangle inequality to the integral in~\eqref{eq:remove} and use \(|\alpha(\sigma_y)|\le1\). This gives~\eqref{eq:purecut}.
\end{proof}

\section{Distant covariance and time averages}\label{sec:filter}

A change at distance \(r\) has little chance to affect a spin in a sufficiently small multiple of \(r\) units of time. Montanari and Semerjian~\cite[Theorem~1 and Section~5]{MS} use finite propagation to bound a local relaxation time from below by a multiple of a point-to-set correlation length at related tolerances. We need the longer time scale \(r^2\) for two tests with bounded supports.

In frustration-free systems Aharonov, Arad, Landau and Vazirani~\cite[Theorem~6.1 and Figure~4]{AALV} use layers of local projections to preserve distant pairings. Gosset and Huang~\cite[Equations~(9)--(10)]{GH} observe that one can insert any polynomial of sufficiently low degree taking the value one at one. They use Chebyshev polynomials to relate correlation length to the spectral gap. Masaoka, Soejima and Watanabe obtain gap bounds from long-range correlations in such systems~\cite[Theorem~1]{MSWgeneral} and for ferromagnetic Ising Glauber dynamics~\cite[Equation~(22)]{MSWising}.

Two direct classical implementations concern the three-dimensional critical Ising ferromagnet. Goel~\cite[Lemmas~4.3--4.4, Theorem~4.1 and Corollary~4.6]{Goel} applies a Chebyshev polynomial in a reversible scan to separated block spin sums. Xu~\cite[Section~13.1, pp.~29--30]{Xu} uses a reversible block scan under static hypotheses. Both preserve a distant pairing exactly to bound a spectral gap. A gap bound alone leaves the spectral weight of an individual test undetermined. Here the continuous-time operator allows influence from arbitrarily far away with small probability. We bound the resulting error explicitly and use a nonnegative polynomial to retain the spectral weights of \emph{both} local observables.

\begin{lemma}\label{lem:filter}
Let \(\mu\) be any Gibbs measure at the given couplings and temperature. Let \(f,g\) be real functions bounded in absolute value by one, each supported on at most two sites. Suppose their supports have graph distance at least an integer \(r\ge1\). Then
\begin{equation}\label{eq:filter}
 |\Cov_\mu(f,g)|\le
 K\sqrt{L_{C_f^\mu}(r^2)L_{C_g^\mu}(r^2)}+\varepsilon_r ,
\end{equation}
where
\[
 \begin{aligned}
 \delta&=\frac{1}{256d\exp(1)},& D&=\frac{2p^2}{1-\exp(-\delta)},\\
 K&=\exp(1)\,p(1+D)^p,& \varepsilon_r&=8\delta r(3/128)^r+D^p r^{-2p}.
 \end{aligned}
\]
The two sites supporting either function may be arbitrarily far apart.
\end{lemma}

\begin{proof}
Use the inner product of \(L^2(\mu)\) and write \(f^\circ=f-\mu(f)\), \(g^\circ=g-\mu(g)\). First, for \(0\le s\le\delta r\),
\begin{equation}\label{eq:local}
 |\langle f^\circ,(P_s-I)g^\circ\rangle|\le 8s\,128^{-r}.
\end{equation}
Indeed for a finite update set \(V\) the derivative of \(\langle f^\circ,P_s^V g^\circ\rangle\) is
\[
 -\sum_{i\in V\cap\operatorname{supp}f}\langle Q_i f,Q_i P_s^V g\rangle .
\]
Here \(\|Q_i f\|_2\le1\). Changing only the initial spin at \(i\) can affect \(g\) only through a path with at least \(r\) rings. By~\eqref{eq:path}, using at most two observed sites and oscillation at most two, the oscillation of \(P_s^V g\) at \(i\) is at most
\[
 4(2ds)^r/r!\le4\,128^{-r},
\]
since \(r!\ge(r/\exp(1))^r\). This bounds \(\|Q_iP_s^Vg\|_2\). There are at most two terms. Integrate and take \(V\) increasing to the lattice to obtain~\eqref{eq:local}.

For \(m=\lfloor r/p\rfloor+1\), take the normalized Fej\'er kernel in the variable \(z=\cos\theta\) and raise it to the \(p\)-th power. Explicitly,
\[
 F_m(\cos\theta)=\left|\frac{1}{m}\sum_{j=0}^{m-1}e^{\mathrm i j\theta}\right|^2,
 \qquad R(z)=F_m(z)^p .
\]
We have \(F_m(z)=m^{-2}\sum_{j,k=0}^{m-1}T_{|j-k|}(z)\), where \(T_j(\cos\theta)=\cos(j\theta)\) is the Chebyshev polynomial. Thus \(R\) has degree at most \(p(m-1)\le r\) and \(R(1)=1\). The sum of absolute monomial coefficients of \(T_j\) is at most \(3^j\) by the recurrence \(T_{j+1}=2zT_j-T_{j-1}\) starting at \(1,z\). The absolute coefficient sum of \(R\) is at most \(3^{p(m-1)}\le3^r\) by submultiplicativity. Using \(P_\delta^j=P_{j\delta}\) and~\eqref{eq:local} term by term gives
\begin{equation}\label{eq:preserve}
 \left|\Cov_\mu(f,g)-\langle f^\circ,R(P_\delta)g^\circ\rangle\right|
 \le 8\delta r(3/128)^r .
\end{equation}

The geometric sum shows that
\[
 0\le F_m(z)\le\min\left(1,\frac{2}{m^2(1-z)}\right)
 \quad(0\le z<1),\qquad F_m(1)=1 .
\]
For a spectral value \(\lambda\ge1\) of \(H\), using \(m>r/p\) gives
\(R(e^{-\delta\lambda})\le D^p r^{-2p}\). For \(0\le\lambda\le1\), concavity gives \(1-e^{-\delta\lambda}\ge(1-e^{-\delta})\lambda\). With \(x=r^2\lambda\), use \(\min(1,D/x)\le(1+D)/(1+x)\), interpreted continuously at zero. We obtain
\begin{equation}\label{eq:multiplier}
 0\le R(e^{-\delta\lambda})
 \le (1+D)^p(1+r^2\lambda)^{-p}
 \le K\int_0^1 u^{p-1}e^{-ur^2\lambda}\dd u .
\end{equation}
The last inequality follows by restricting the integral to \(0\le u\le(1+r^2\lambda)^{-1}\).

The integral in~\eqref{eq:multiplier} is the spectral multiplier whose quadratic form on \(f^\circ\) equals \(L_{C_f^\mu}(r^2)\), by \(t=ur^2\). On \([0,1]\), apply Cauchy--Schwarz to the nonnegative filtered operator and use~\eqref{eq:multiplier} in each quadratic form. On \((1,\infty)\), the contribution to the inner product is at most \(D^p r^{-2p}\) in absolute value since the centered functions have \(L^2\) norms at most one. Combining with~\eqref{eq:preserve} proves~\eqref{eq:filter}.
\end{proof}

\section{Summing the shell and integrating in time}\label{sec:rates}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(r\), and use \(y\) from~\eqref{eq:pair} with \(\|y\|_\infty\ge 2r+1\). Each endpoint of an edge \(e\in\calC_r\) has sup norm \(r\) or \(r+1\). Thus both sites of \(Y=\sigma_0\sigma_y\) have graph distance at least \(r\) from the support of every \(X_e\) on the shell. Apply Lemma~\ref{lem:filter} in \(\Gamma\), then take the Euclidean norm over the shell. By~\eqref{eq:lower},
\begin{align*}
 h_0
 &\le K\,\E\sqrt{L_{C_Y^\Gamma}(r^2)
           \sum_{e\in\calC_r}L_{C_{X_e}^\Gamma}(r^2)}
           +\sqrt{|\calC_r|}\,\varepsilon_r\\
 &\le K\sqrt{p^{-1}|\calC_r|L_B(r^2)}
           +\sqrt{|\calC_r|}\,\varepsilon_r .
\end{align*}
The second line uses Cauchy--Schwarz in \((J,\Gamma)\), \(L_{C_Y^\Gamma}(r^2)\le 1/p\), and translation and coordinate symmetries.

If \(B(\infty)=0\), start from Lemma~\ref{lem:pure} and apply Lemma~\ref{lem:filter} to \(\sigma_0,X_e\) in \(\alpha\). The same norm inequality and Cauchy--Schwarz now give
\begin{align*}
 h_0
 &\le K\,\E_*\sqrt{L_{C_{\sigma_0}^\alpha}(r^2)
           \sum_{e\in\calC_r}L_{C_{X_e}^\alpha}(r^2)}
           +\sqrt{|\calC_r|}\,\varepsilon_r\\
 &\le K\sqrt{L_S(r^2)|\calC_r|L_B(r^2)}
           +\sqrt{|\calC_r|}\,\varepsilon_r ,
\end{align*}
using~\eqref{eq:spinpure} and~\eqref{eq:bondpure}. In both arguments the first factor is common to the whole shell. The first-moment estimate~\eqref{eq:cut} allows Cauchy--Schwarz \emph{after} taking the square root of the product, with no independence assumption on the spectral quantities.

By~\eqref{eq:size}, the error is at most \(\sqrt M\,r^a\varepsilon_r\). Choose \(r_0\) so that this is at most \(h_0/2\) for \(r\ge r_0\), possible since \(p>a\). Subtract the error and square to give
\begin{align*}
 L_B(r^2)&\ge \frac{p h_0^2}{4K^2 M}r^{-2a},\\
 L_S(r^2)L_B(r^2)&\ge\frac{h_0^2}{4K^2 M}r^{-2a}
 \qquad\text{if }B(\infty)=0 .
\end{align*}
For \(r^2\le T<(r+1)^2\), nonnegativity of \(C\) gives \(L_C(r^2)\le 4^p L_C(T)\). Since \(r^{-2a}\ge T^{-a}\), we obtain~\eqref{eq:Bbound} and~\eqref{eq:product} with
\[
 c=\frac{h_0^2}{4K^2 M\,4^{2p}},\qquad T\ge T_0:=\max(2,r_0^2).
\]

If \(B(\infty)>0\), then \(L_B(T)\ge B(\infty)/p\), so \(T^a L_B(T)\to\infty\). Otherwise both \(S\) and \(B\) tend to zero. Hence \(L_S,L_B\to0\) by bounded convergence in \(L_C(T)=\int_0^1u^{p-1}C(uT)\dd u\). Dividing~\eqref{eq:product} by each vanishing factor in turn shows that both \(T^aL_B(T)\) and \(T^aL_S(T)\) tend to infinity.

For \(0<h<p\) and \(T\ge1\), Tonelli's theorem gives
\begin{equation}\label{eq:tonelli}
 \int_1^T v^{h-1}L_C(v)\dd v
 =\int_0^T t^{p-1}C(t)\int_{\max(1,t)}^T v^{h-p-1}\dd v\dd t
 \le \frac{I_C(h,T)}{p-h}.
\end{equation}
At \(h=a\), the left side divided by \(\log T\) is a logarithmic average of \(v^a L_C(v)\), which tends to infinity in the cases just proved. This establishes~\eqref{eq:diverge} and its spin counterpart.

For the remaining assertions assume \(B(\infty)=0\). Since \(p\ge1\), \(I_C(1,T)\ge T L_C(T)\). Applying~\eqref{eq:product} gives the first line of~\eqref{eq:ordinary} with exponent \(2-a=(5-d)/2\). For \(0<h<a\), take the square root in~\eqref{eq:product} and integrate with weight \(v^{a/2-1}\). Cauchy--Schwarz and~\eqref{eq:tonelli} give
\begin{align*}
 \sqrt c\,\log(T/T_0)
 &\le\int_{T_0}^T
 \sqrt{v^{h-1}L_S(v)\,v^{a-h-1}L_B(v)}\dd v\\
 &\le\left(\frac{I_S(h,T)\,I_B(a-h,T)}{(p-h)(p-a+h)}\right)^{1/2}.
\end{align*}
For \(T\ge T_0^2\) we conclude that
\[
 I_S(h,T)I_B(a-h,T)\ge
 \tfrac14 c(p-h)(p-a+h)(\log T)^2.
\]
When \(d=5\), take \(a=2\) and \(h=1\), proving~\eqref{eq:ordinary} with \(c'=c(p-1)^2/4\).
\end{proof}

\subsection*{Scope}
These bounds concern time integrals averaged over the selected periodic limit. They give neither samplewise estimates nor a pointwise power law in time. If the bond plateau is positive, it already forces divergence of the bond integral and the proof gives no rate for relaxation above that plateau. The cut inequality bounds the distant spin correlation from above by the shell response. Even a large response alone therefore gives no positive lower bound on \(q\). Whether any finite dimension and positive finite temperature admit a periodic limit with persistent blue density imbalance remains unresolved.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}